\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},pdftitle={Fractional packing of local projections for Cartesian domination}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Local projections for Cartesian domination]{Fractional packing of local projections for Cartesian domination}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
We combine anchored projections on overlapping partial targets in a Cartesian product. For every $n\ge 2$ we construct a diameter-two graph $G_n$ with domination number $3n$ and independence-domination number $n+1$. Every dominating placement on $G_n\square H$ gives $6n$ dominating sets of $H$ using each column at most twice its capacity. The sets retain prescribed row supports. On these graphs fractional packing of targets of rank at most three has value $3n$, whereas disjoint packing of such targets has value three. Static fractional reception restricted to these layers gives at most $14n/5$. We show that allowing receivers to cross layers restores the full $3n$. More generally, the constraints for combining local projections can realize the fractional matching polytope of any finite hypergraph without empty edges.
\end{abstract}
\maketitle
\section{Local projections}
Let $G,H$ be finite simple graphs. We write $N_G[S]$ for the union of the closed neighborhoods of the vertices in $S$. The rank of a target $A\subseteq V(G)$ is
\[
 r_G(A)=\min\{|S|: A\subseteq N_G[S]\}.
\]
In particular $r_G(V(G))=\gamma(G)$. A placement $D\subseteq V(G)\times V(H)$ has column states $S_h=\{v:(v,h)\in D\}$, capacities $m_h=|S_h|$, and row supports $R_v=\{h:v\in S_h\}$. It dominates $A\times V(H)$ in the Cartesian product exactly when
\begin{equation}\label{v:col}
 A\setminus N_G[S_h]\subseteq\bigcup_{j\sim_H h} S_j\qquad(h\in V(H)).
\end{equation}
Only rows in $B_A=N_G[A]$ can help. Set $m_h(A)=|S_h\cap B_A|$.

We call a nonempty target $A$ \emph{projectable} if for every $H$ and every placement satisfying \eqref{v:col} there are $r_G(A)$ dominating sets $T_i$ of $H$ (repetitions allowed) with
\[
 \sum_i\mathbf 1_{T_i}(h)\le m_h(A)\qquad(h\in V(H)).
\]
An anchored projection additionally requires $R_{a_i}\subseteq T_i$ for specified distinct $a_i\in A$. We always specify anchors independently of the partner and the placement.

Vizing's conjecture asks whether $\gamma(G\square H)\ge\gamma(G)\gamma(H)$ for all pairs. We construct first factors with overlapping neighborhoods for which an explicit packing of anchored local projections gives this inequality. For a fixed $G$ maximize
\begin{equation}\label{v:pack}
 \sum_A \lambda_A r_G(A),\qquad
 \lambda_A\ge0,\quad
 \sum_{A:\,v\in B_A}\lambda_A\le1\quad(v\in V(G))
\end{equation}
over projectable targets of rank at most three. Denote the optimum by $p_3(G)$ and its binary counterpart by $q_3(G)$. The latter uses pairwise disjoint $B_A$.

\begin{theorem}\label{v:main}
For every $n\ge2$ there is a connected graph $G_n$ of diameter two with
\[
 q_3(G_n)=3,\qquad p_3(G_n)=\gamma(G_n)=3n,\qquad
 \gamma^i(G_n)=n+1 .
\]
Here $\gamma^i(G)$ is the maximum of $r_G(I)$ over independent $I$. Every dominating placement on $G_n\square H$ admits $6n$ dominating sets of $H$, each containing a specified row support, with total incidence at each $h$ at most $2m_h$. In particular, for every nonnegative column cost vector $z$,
\[
 \sum_h z_h m_h\ge 3n\,\gamma_z(H),
 \qquad \gamma_z(H)=\min_{T\text{ dominates }H}\sum_{h\in T} z_h.
\]
\end{theorem}

The restriction to rank at most three in the two packing parameters is important. The theorem separates these two packing procedures. It leaves open whether the displayed multiplicity two can be reduced to one with $3n$ sets. We also determine the loss incurred by restricting Han's fractional reception method to individual layers.

\subsection*{Context}
Aharoni and Szab\'o \cite{v:as} give the coefficient $\gamma^i(G)$. Han \cite[Sections 3--4]{v:han} develops static fractional reception and certificates that can use other columns. Wu and Peng \cite[Sections 1--5]{v:wp} study anchored projections, arbitrary column costs and partial targets. Their theorems supply the local rank-three input below. Fang \cite{v:fang} realizes extremal profiles for two-packing and fractional domination on split graphs. Chen \cite{v:chen} uses pairs of projections with prescribed rows for several classes including Paley graphs. Our packing variables index partial targets carrying entire projection procedures. The linear summation in \eqref{v:pack} is elementary. The focus here is the realization of prescribed overlaps and equality in the resulting bound at unbounded rank.

\section{Two ways to produce local projections}
The following transfer observation keeps the cost at each column.

\begin{lemma}\label{v:proxy}
Write $F=G[A]$. Suppose every $u\in B_A$ has a representative $\pi(u)\in A$ with
\[
 \pi(u)=u\ (u\in A),\qquad N_G[u]\cap A\subseteq N_F[\pi(u)] .
\]
Then $r_G(A)=\gamma(F)$. Any anchored projection theorem for the full target of $F$ applies to $A$ with the same anchors.
\end{lemma}
\begin{proof}
Replace each member of $S_h\cap B_A$ by its representative and discard duplicates. Every horizontal domination of a target row persists, and vertical suppliers in the target retain their original row. This proves the assertion about placements, since the new column size is at most $m_h(A)$. The same replacement applied to a minimum cover of $A$ proves the rank assertion.
\end{proof}

Here is an alternative criterion not requiring representatives. It recalls the argument behind three public Lean contributions \cite{v:lean} and explains the link with disjoint budgets. Let $a_1,a_2,a_3\in A$ be independent, and put
\[
 C_i=(A\cap N_G[a_i])\setminus\bigcup_{j\ne i}N_G[a_j].
\]
\begin{proposition}\label{v:petals}
Suppose $r_G(A)=3$ and no row covers two whole sets $C_i$. Then $A$ is projectable with anchors $a_i$.
\end{proposition}
\begin{proof}
For clarity we give the allocation. A state $S=S_h\cap B_A$ requests color $i$ if it meets $C_i$ or covers it. At a singleton every request implies coverage of $a_i$. A row in $C_i$ misses the other anchors, so no singleton has two requests. A state with more requests than tokens is therefore a pair requesting all three colors. Such a pair meets at most one block, since tokens in two different blocks miss the remaining anchor. It contains no anchor, since removing that anchor would leave two requests on a singleton. Call these pairs exceptional.

Give ordinary columns their requested colors, adding any color to a nonempty state with none. At an exceptional column keep the color of its hit block if an ordinary nonempty neighbor lacks that color. There is at most one such obligation. Every exceptional column has a nonempty neighbor by \eqref{v:col}. If this neighbor is ordinary, some ordinary neighbor displays a color that can be omitted. Indeed, if the only color displayed there is obligatory, its imposing neighbor displays another color. At exceptional columns having an ordinary nonempty neighbor choose such an omission. At the others choose an omission outside the obligation, different from the omission of some exceptional neighbor. This can be done along a spanning tree of each nontrivial remaining component, choosing from lists of size at least two. An isolated remaining column has an already assigned exceptional neighbor and avoids its omission.

Each exceptional column displays both colors other than its omission. Every empty column sees all three actual anchors at neighbors. For an ordinary nonempty column lacking $i$, a missed row of $C_i$ must be supplied by a neighbor. That neighbor displays $i$ by request or obligation. This proves domination in all colors and preserves the anchors.
\end{proof}

For instance, suppose $r_G(A)=3$ and $F=G[A]$ is the Petersen graph on the pairs of a five-set, adjacent for disjointness, take $12,13,23$. Each pair of the private sets together with the remaining anchor's closed neighborhood covers $A$. Indeed, the only row of $A$ adjacent to more than one anchor is $45$, adjacent to all three. Thus a row covering two private sets contradicts $r_G(A)=3$. More generally, taking one further target $\{x\}$ with $N_G[x]$ disjoint from $B_A$ gives four projections by ordinary addition. This is the disjoint case motivating the packing below.

\section{Combining targets}
\begin{lemma}\label{v:sum}
Every feasible family in \eqref{v:pack}, even without the rank cutoff, has value at most $\gamma(G)$. If the weights are rational with common denominator $d$, every dominating placement yields $d\sum_A\lambda_A r_G(A)$ dominating sets with column loads at most $d m_h$. Any local anchor requirements are retained.
\end{lemma}
\begin{proof}
A minimum dominating set $D_0$ of $G$ uses at least $r_G(A)$ rows in $B_A$. Multiply by $\lambda_A$ and sum. For the second assertion take $d\lambda_A$ copies of the projection for $A$. Their total load at $h$ is at most
\[
 d\sum_A\lambda_A m_h(A)
 =d\sum_{v\in S_h}\sum_{A:\,v\in B_A}\lambda_A\le d m_h .
\]
\end{proof}

A hypergraph below has a finite ground set and indexed nonempty edges $e$. Its fractional matching constraints are $x_e\ge0$ and $\sum_{e\ni u}x_e\le1$ for each ground point $u$.

\begin{proposition}\label{v:real}
Let $F$ be a nonempty graph admitting an anchored full projection at its domination number. Any finite hypergraph with at least one edge can be realized by specified targets isomorphic to $F$, preserving rank and anchors, so that \eqref{v:pack} on these targets without the rank cutoff is exactly the fractional matching system.
\end{proposition}
\begin{proof}
Take a separate copy $A_e$ of $F$ for each edge, with no edges between copies. Add a clique of vertices $t_u$ indexed by ground points belonging to some edge. Join $t_u$ to one fixed row in each $A_e$ with $u\in e$, and to no other copy rows. Lemma~\ref{v:proxy} applies. The constraints at $t_u$ are precisely the desired inequalities. Copy rows contribute only the redundant bounds $x_e\le1$. For an empty edge family the empty list of targets suffices.
\end{proof}

\section{Tight packings at diameter two}
Let $F$ have diameter two and domination number $k\ge2$. Suppose it admits an anchored projection with $k$ colors. Fix a minimum dominating set $d_1,\ldots,d_k$ in $F$, which need not be the anchors. Choose integers
\[
 2\le t\le k,\qquad n\ge t.
\]
Construct a graph $G(F,n,t)$ with $n$ modules. In each module replace every vertex of $F$ by a $t$-clique. Two different cliques in the module are completely joined when their original vertices were adjacent and are otherwise nonadjacent. Write the resulting rows as $(i,j,v)$ with module $i$, layer $j\in\{1,\ldots,t\}$, and $v\in V(F)$. Each target $A_{ij}=\{(i,j,v):v\in V(F)\}$ induces $F$. Initially different modules are nonadjacent.

For every selection of $t$ distinct modules and of one row $(i,j_i,v_i)$ in each selected module, add one vertex. Join this vertex to the selected rows and also to $(i,j_i,d_{j_i})$ in each selected module. These additional vertices, called satellites, form a clique. No other edges are added.

\begin{theorem}\label{v:t}
The graph $G(F,n,t)$ has diameter two and domination number $kn$. The unique optimum in \eqref{v:pack} restricted to the $nt$ layers, without the rank cutoff, is $\lambda_{ij}=1/t$. The resulting projection uses $knt$ sets at column multiplicity $t$. Moreover
\[
 \gamma^i(G(F,n,t))\le n\gamma^i(F)+1.
\]
\end{theorem}
\begin{proof}
Rows in the same module have distance at most two by hypothesis. Rows in different modules occur in a common selection, since $2\le t\le n$. Each module row has a satellite neighbor and the satellites form a clique. These observations give diameter two, with equality witnessed by rows in distinct modules.

Fix a layer. A row elsewhere in its module can be represented by the copy of its original vertex in the layer. Each satellite meeting the layer sees at most two of its vertices, whose originals are at distance at most two. A closed neighborhood contains both. Thus Lemma~\ref{v:proxy} applies, with rank $k$ and the prescribed anchors of $F$.

A module row belongs to precisely the $t$ layer neighborhoods of its module. A satellite belongs to precisely the $t$ layer neighborhoods it selected. Hence $\lambda_{ij}=1/t$ is feasible with value $kn$. Lemma~\ref{v:sum} gives the lower bound and the asserted projection. For an upper bound on domination, take $(i,j,d_j)$ for $1\le j\le t$ and $(i,1,d_j)$ for $t<j\le k$ in every module. These dominate all module rows by construction. Every satellite sees a selected $d_j$ in each of its chosen layers.

At an optimum the module constraints $\sum_j\lambda_{ij}\le1$ must all be equalities. Set $M_i=\max_j\lambda_{ij}$. Each $M_i\ge1/t$, while the satellite constraints give $\sum_{i\in I}M_i\le1$ on every $t$-element set $I$ of modules. Thus each $M_i=1/t$, forcing all the weights. Finally an independent set contains at most one satellite. Its part in each module projects to an independent set of $F$, dominable by at most $\gamma^i(F)$ rows. One additional row handles the possible satellite.
\end{proof}

The denominator assertion concerns the specified list of targets. It need not impose a denominator on arbitrary projections. For $t=2$ an additional observation is that the layer neighborhoods intersect pairwise, even for layers in unrelated modules. No pair of these local projections can be charged disjointly.

\section{An explicit separation}
Use the graph $F$ called $G_8$ in Han \cite[Proposition 3.16]{v:han}, with vertices $0,\ldots,7$ and edges
\[
 01,\ 05,\ 07,\ 12,\ 13,\ 24,\ 25,\ 27,\ 34,\ 36,\ 45,\ 47,\ 56,\ 67 .
\]
Here $ab$ denotes an unordered pair. The closed neighborhoods, in order, are
\[
 0157,\quad0123,\quad12457,\quad1346,\quad
 23457,\quad02456,\quad3567,\quad02467.
\]
They intersect pairwise, and no two have union the whole vertex set, as is seen directly from this list. The triple $0,2,3$ is independent and dominating. In particular $\gamma(F)=3$. Wu and Peng \cite[Theorem 4.1]{v:wp} give an integral projection preserving this triple, since every column size at rank three is zero, one or at least two. Alternatively $0,3$ miss just $2$, so their Theorem 3.1 also applies.

For completeness we spell out the rank-three argument of
\cite[Theorem 4.1]{v:wp}. Use the independent triple as colors.
A singleton row may display any color in its closed neighborhood.
Fix a default choice per row. Give full palettes to columns of size
at least three. A pair must omit one color absent from its rows.
If no neighbor has size at least two, the pair misses some row since $\gamma(F)=3$.
Freeze a supplying singleton at that row's default color and omit
it at the pair. This preserves all prescribed colors, and repeated requests
agree. A pair of anchors can always omit the third color, which
independence forces a neighbor to supply. Each remaining pair has
at least two possible omissions and a neighbor of size at least
two. Use distinct omissions along a spanning tree of each nontrivial
component of these pairs. An isolated pair omits a color displayed
by an already assigned neighbor of size at least two.

Minimize the number of same-color incidences across edges by varying
the unfrozen singletons. At one such column at most one color is
absent among the neighbors. Indeed, if they all have size at most
one, their colors together with the singleton row dominate $F$ by
\eqref{v:col}, so at least two colors occur. A missing color is
available to the singleton since its anchor has no vertical supplier.
Switching to it if necessary strictly decreases the count. Frozen
singletons see both other colors at their requesting pair, and empty
columns see every anchor. This proves the required local assertion.

The maximal independent sets of $F$ are
\[
 023,\quad026,\quad046,\quad146,\quad157,\quad357.
\]
These can be read off by first deciding whether $0$ is present, and then whether $1$ is present. These triples have common neighbors $1,5,5,3,0,4$, respectively.
In particular $\gamma^i(F)=1$. The only common neighbor of $146$ is $3$.

\begin{proof}[Proof of Theorem~\ref{v:main}]
Take $G_n=G(F,n,2)$ with $d_1=0,d_2=2,d_3=3$. Theorem~\ref{v:t} and Lemma~\ref{v:sum} give $p_3(G_n)=3n$ and $\gamma^i(G_n)\le n+1$.
For the reverse bound, take $146$ in the first layer of every module
and one satellite selecting $(j,v)=(2,2)$ in two modules. The resulting
set is independent. A satellite covers at most two of the $3n$ module
rows just chosen, since $d_1=0$ does not belong to $146$. A module row
covers at most three. To cover them with $n$ rows would require a
copy of vertex $3$ in every module. These copies all miss the selected
satellite. Thus $\gamma^i(G_n)=n+1$.

 In a graph of diameter two the closed neighborhoods of any two nonempty targets meet. This gives $q_3(G_n)\le3$ and one layer gives equality. Weight the $6n$ dominating sets by the column costs. Their total cost is at least $6n\gamma_z(H)$ and at most $2\sum_h z_hm_h$.
\end{proof}

Taking $t=3$ instead gives a unique optimum of denominator three on the specified targets, with the same two packing values when $n\ge3$. In this case $\gamma^i(G(F,n,3))=n$. Indeed, the first-layer
triples $146$ require at least $n$ rows since each row covers at most
three of their vertices. For the upper bound, consider an arbitrary
independent set. In each of three modules list its at most three rows,
padding to length three with arbitrary module rows. For each of the
three positions choose the satellite selecting the rows in that
position across the three modules. These satellites cover the listed
rows and the entire satellite clique. One row per remaining module
suffices since $\gamma^i(F)=1$.

\subsection*{Static reception on the same layers}
For a target $A$ consider nonnegative weights $w_P$ on nonempty subsets $P\subseteq A$. Say $S\subseteq B_A$ receives $P$ if $S\cap P\ne\varnothing$ or $P\subseteq N_G[S]$. The local static constraints are
\[
 \sum_{P\text{ received by }S} w_P\le |S|\qquad(S\subseteq B_A).
\]
Indeed the columns receiving a fixed $P$ dominate the partner by \eqref{v:col}. These constraints are Han's fractional reception constraints restricted to the target. Under the representative condition of Lemma~\ref{v:proxy}, the system is equivalent to the system on $F$, since taking representatives preserves each reception and never increases the state size. Conversely every state internal to $F$ is available.

\begin{proposition}
On the specified layers of $G(F,n,t)$ for $F=G_8$, replacing each local dynamic projection by any feasible static reception on that layer and combining them by \eqref{v:pack} yields at most $14n/5$.
\end{proposition}
\begin{proof}
Han \cite[Section 3.4]{v:han} reports the value $14/5$ on $G_8$.
For the upper bound use the following seven states, with the unique
vertex missed by their closed neighborhoods listed below them.
\[
\begin{array}{c|rrrrrrr}
 S_x&03&07&12&15&26&37&45\\ \hline
 x&2&3&6&7&0&5&1
\end{array}
\]
If $S_x$ fails to receive $P$, then $x\in P$ and $S_x\cap P=\varnothing$.
Two failures require $y\notin S_x$ and $x\notin S_y$. The possible
pairs are
\[
 01,\ 05,\ 07,\ 12,\ 13,\ 25,\ 27,\ 36,\ 56,\ 67 .
\]
This graph is triangle-free. All edges except $13$ run between
$\{0,2,6\}$ and $\{1,3,5,7\}$, and $1,3$ have no common neighbor.
Thus every $P$ is received at least five times. Sum the seven constraints
to obtain $5\sum_P w_P\le14$. The sum of the layer weights is at most
$n$ by the module constraints.
\end{proof}

\section{Allowing receivers to cross layers}\label{v:cross}
The preceding restriction to single layers changes the answer.
We give a finite certificate for the unrestricted static problem.
Write $\operatorname{FR}^*(G)$ for the maximum of $\sum_P w_P$ in
the static system with $A=V(G)$. Testing a minimum dominating set
gives $\operatorname{FR}^*(G)\le\gamma(G)$.

\begin{theorem}\label{v:static}
For the two-layer graphs in Theorem~\ref{v:main},
$\operatorname{FR}^*(G_n)=3n$. Receivers contained in individual
modules suffice.
\end{theorem}
\begin{proof}
Within a module, index the layers by $0,1$ instead of $1,2$, so
their designated vertices have indices $0,2$. Use the following
six five-element subsets of $V(F)$.
\[
 01245,\quad 01267,\quad 01347,\quad 03467,\quad 12356,\quad 23456 .
\]
Lift each subset in all $2^5$ ways by choosing one of the two copies
of each vertex. Give each of the resulting $192$ sets weight $1/64$.
This gives weight three per module.

Fix a global state. In this module write $S$ for its module rows,
$s=|S|$, and $A$ for the set of distinct choices $(j,v)$ made in
the module by satellites in the state. Put $a=|A|$. The covered rows
in this module are exactly
\[
 D=\bigcup_{(j,v)\in S}\big(\{0,1\}\times N_F[v]\big)
       \ \cup\ A\ \cup\ \{(j,2j):(j,v)\in A\}.
\]
We claim that at most $64s+32a$ of the lifts intersect $S$ or are
contained in $D$. This is automatic when $2s+a\ge6$. For the other
cases the following table gives the maximum number, including lifts
that meet both tests only once.
\[
\begin{array}{c|rrrrrr}
 &a=0&1&2&3&4&5\\ \hline
 s=0&0&0&0&1&2&4\\
 s=1&64&80&96&120&-&-\\
 s=2&128&160&-&-&-&-
\end{array}
\]
For example, with one module row and no satellites the hit test
counts $16$ lifts for each pattern containing its original vertex.
None of the six patterns lies inside a closed neighborhood of $F$.
The maximum of four occurrences gives the entry $64$.

\newpage
The full calculation tests $20\,077$ local pairs $(S,A)$, independently
of $n$. Here is complete pseudocode for this check. The loops use
ordinary subsets, including the empty set when the size is zero.
\begin{verbatim}
V = {0,1} x {0,...,7}
for s = 0,1,2:
    for a = 0,...,5-2*s:
        best = 0
        for S in subsets(V,s):
            for A in subsets(V,a):
                D = A union {(j,2*j) for (j,v) in A}
                for (j,v) in S:
                    D = D union ({0,1} x N[v])
                total = 0
                for P in the 192 lifts:
                    if P meets S or P is contained in D:
                        total = total+1
                best = max(best,total)
        assert best <= 64*s+32*a
\end{verbatim}
Thus the received weight in this module is at most $s+a/2$. In
summing these bounds each selected satellite contributes at most
two choices across all modules. This proves feasibility and hence
the theorem.
\end{proof}

The mixed receivers give the numerical bound without specifying
anchors. The layer projections give an additional conclusion about
the row supports of the dominating sets of the partner. Whether
$3n$ integral sets can retain a prescribed choice of anchors at
the original capacities is a separate question.

The six subsets in Section~\ref{v:cross} were found by mixed integer
optimization. Only the finite check displayed there is needed for the
proof, and it was run using integer set operations in Python.

\subsection*{AI assistance}
OpenAI Codex (GPT-6) generated the principal arguments and most of the text. It was also used to search the literature, check the proofs in a separate pass and prepare the manuscript. The new results here have not been formally verified in Lean.

\end{document}